\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\vac}{\ket{0^n}}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\overline{\mathbb D}}
\newcommand{\W}{\mathcal W}

\title[The spectral gap of EPR-like Hamiltonians]{The spectral gap of EPR-like Hamiltonians\\ is at least \(1-s^2\)}
\author{Chris Ozols}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
We prove Conjecture~3 of B.~Wong, S.~Bravyi, D.~Gosset and Y.~Liu on the spectral gap of EPR-like Hamiltonians. On a connected graph with at least two vertices, put one qubit at each vertex and sum the operators $-\ket{\phi_s}\bra{\phi_s}$ over the edges, where $\ket{\phi_s}=\ket{00}+s\ket{11}$ and $0\le s<1$. The two smallest eigenvalues differ by at least $1-s^2$, with equality on every star with at least three vertices. For $0<s<1$ this improves the previous general bound of $(1-s^2)/2$ by a factor of two on connected nonstar graphs with at least four vertices and at least one leaf. Both conclusions of the conjecture have been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a simple graph with vertex set $\{1,\dots,n\}$ and edge set $E$. At each vertex we put a qubit, a copy of $\C^2$ with orthonormal basis $\ket0,\ket1$. The tensor products of these basis vectors give the basis $\ket x$, $x\in\{0,1\}^n$, of $(\C^2)^{\otimes n}$. Write $\bra v$ for the adjoint of $\ket v$. Following Wong, Bravyi, Gosset and Liu~\cite[Section~5.4, (63)--(65)]{WBGL}, put
\[
 \ket{\phi_s}=\ket{00}+s\ket{11},\qquad
 A_{ij}=\ket{\phi_s}\bra{\phi_s}_{ij},\qquad H_s=-\sum_{ij\in E} A_{ij}.
\]
Here $ij$ is the unordered pair $\{i,j\}$ and $A_{ij}$ acts as the indicated outer product on $i,j$ and as the identity elsewhere. Thus $\ket{\phi_s}$ is unnormalized and each edge has weight one. Write $\Delta(H_s)$ for the second smallest eigenvalue minus the smallest, counting multiplicities on the full space.

In \emph{Lee-Yang tensors and Hamiltonian complexity}~\cite[Section~5.5, p.~24]{WBGL}, Benjamin Wong, Sergey Bravyi, David Gosset and Yinchen Liu made the following conjecture.
\begin{quote}
\textbf{Conjecture 3.} \emph{Suppose $n\ge 2$, $s\in[0,1)$, and the interaction graph is connected. Then the spectral gap between the smallest and the second smallest eigenvalues of $H_s$ is at least $1-s^2$. This lower bound is attained on star graphs with $n\ge 3$ vertices.}
\end{quote}
We prove the conjecture for every real $s$ in the stated interval. This is an exact spectral assertion with no input encoding, precision parameter or running time bound.

\begin{theorem}\label{thm:main}
Suppose $G$ is connected, $n\ge2$ and $0\le s<1$. Then $\Delta(H_s)\ge1-s^2$. If $n\ge3$ and the edges are exactly the pairs joining one vertex to all the others, then $\Delta(H_s)=1-s^2$.
\end{theorem}

\subsection*{Earlier bounds}
Write $t=s^2$, $d=1-t$ and $\delta=\min_i\deg(i)$. For connected graphs with $n\ge2$, Wong et al.~\cite[Lemma~12]{WBGL} proved that the ground state is unique up to scaling and has even weight parity. Their Lemma~13 states equality on stars with $n\ge3$. A correction to the proof of Lemma~13 concerns the second largest eigenvalue of $-H_s$ on the even subspace ($t$ in place of $3t$ for $n=3$) and does not affect the statement of Conjecture~3. We use their two-dimensional invariant subspaces and prove the lower bound on the full space independently.

Let $X$ interchange the two basis vectors, $Z=\operatorname{diag}(1,-1)$ and $Y=\sqrt{-1}\,XZ$. As in~\cite[(65)]{WBGL},
\[
 A_{ij}=\frac{1+t}{4}(I+Z_iZ_j)+\frac d4(Z_i+Z_j)
             +\frac s2(X_iX_j-Y_iY_j).
\]
Indeed, the diagonal is $(1,0,0,t)$ and the last term interchanges $\ket{00}$ and $\ket{11}$ with coefficient $s$ and kills the other two vectors. The $Z_iZ_j$ coefficient dominates both transverse coefficients in absolute value since $1+t-2s=(1-s)^2$. The $Z$ field at $i$ is $\mu_i=d\deg(i)/4$.

For Suzuki--Fisher Hamiltonians on arbitrary graphs, Bravyi, Gosset, Liu and Wong~\cite[Definition~1 and Theorem~1]{BGLW} proved the gap bound $2\min_i\mu_i$ for nonnegative longitudinal fields. They noted in~\cite[footnote~1]{BGLW} that this resolves Conjecture~3 up to a constant factor. The scalar term above does not affect the gap. Thus, as Wei~\cite[Section~5.4, p.~31]{Wei} pointed out,
\[
                    \Delta(H_s)\ge d\delta/2.
\]
This gives the conjectured bound for $\delta\ge2$ and half of it for $\delta=1$. Wei~\cite[Theorem~4.8]{Wei} also proved a general result on polynomials of bounded degree in each variable. If a semigroup preserves nonvanishing on the open unit polydisk, adding $-2\sum_i\mu_i z_i\partial_{z_i}$, $\mu_i>0$, to its generator separates the largest real part of an eigenvalue from the others by at least $2\min_i\mu_i$. Hofgard~\cite[Theorem~6.10]{Hof} obtained $d/2$ on every connected graph with $n\ge2$.

Rayudu and Takahashi~\cite[Definition~1 and Theorem~11]{RT} proved a gap of at least $h/4$ on arbitrary graphs for their Lee--Yang interactions with a uniform field $-h\sum_i Z_i$, $h>0$, and no other fields. For the interactions above their condition is again $(1+t)/4\ge s/2$. On an $r$-regular graph with $r\ge1$ we can take $h=rd/4$, giving $rd/16$. On an irregular graph our field is nonuniform.

The single edge has gap $1+t$. For $0<s<1$ we improve the previous general lower bound by a factor of two on connected nonstar graphs with at least four vertices and at least one leaf. Rayudu and Takahashi~\cite[Section~1.1]{RT} and, independently, Bravyi et al.~\cite[Corollary~2 and p.~8]{BGLW} already obtained the application to bipartite Quantum Max-Cut discussed in~\cite[Section~5.5]{WBGL}.

\subsection*{Outline}
We divide the matrix into blocks according to which bit strings can be reached from one another by changing $00$ to $11$ or conversely on an edge. In blocks containing no strings of weight one, a ratio of two generating polynomials with denominator nonzero at the origin has zero first derivatives there. This doubles the exponent in the diameter estimate of Bravyi et al.~\cite[proof of Theorem~2]{BGLW}. We use the estimate along the evolution as in Wei~\cite[Proposition~4.10]{Wei}.

For the other blocks we expand the action of the matrix on products of pairs with a single marked vertex. The difficulty occurs when the mark is a leaf and its neighbor already belongs to a pair. We correct the comparison by allowing an exchange of the mark with a leaf in a pair. We need no assumption about which parity contains the second eigenvalue, the subject of Conjecture~2 of~\cite{WBGL}.

\section{The blocks}\label{sec:blocks}

Assume $G$ is connected, $n\ge2$ and $0\le s<1$. Put $A=-H_s$ and $m=|E|$. We seek the difference of the two largest eigenvalues of $A$. When $s=0$ the matrix is diagonal. A string whose ones form the set $S$ has eigenvalue $m$ minus the number of edges meeting $S$. For nonempty $S$ this loss is at least $\delta$, with equality for a vertex of minimum degree. Thus the gap is $\delta\ge1$, with equality on stars. For $n=2$ the matrix has rank one and its nonzero eigenvalue is $\|\ket{\phi_s}\|^2=1+t\ge d$. Henceforth $n\ge3$ and $0<s<1$.

Join two different strings $x,y$ if $\bra x A\ket y>0$. These are exactly the moves in the outline. The coordinate subspaces of the connected components are called blocks. Each $A_e$ preserves every block, since its entries lie between zero and the corresponding entries of $A$. The weight of $x$ is the number of its ones, and a \emph{singleton} is a string of weight one. Let $\W$ be the sum of the blocks containing no singleton. It contains the vacuum $\Omega=\vac$, since weight parity is preserved.

We recall two elementary facts. A real symmetric matrix has an orthonormal basis of real eigenvectors. Indeed, at a unit vector maximizing its quadratic form, differentiation in every perpendicular direction gives zero, so it is an eigenvector. Its orthogonal complement is invariant and induction gives the assertion. This basis also works over $\C$. For a nonnegative symmetric matrix with connected graph of positive off-diagonal entries, a maximizing vector can be taken strictly positive. Replacing its entries by their absolute values cannot decrease the form, and a zero entry would force zeros at all its neighbors by the eigenvector equation.

Let $\lambda$ be the largest eigenvalue on the block of $\Omega$. Then $\lambda\ge\langle\Omega,A\Omega\rangle=m$. Each $A_e$ is positive semidefinite, being an outer product tensored with an identity. Thus all eigenvalues in this block lie in $[0,\lambda]$, so the limit
\[
 \psi=\lim_{r\to\infty}\lambda^{-r}A^r\Omega
\]
is the orthogonal projection of $\Omega$ onto the $\lambda$-eigenspace in this block. It is nonzero by the positivity just proved. Thus $\psi$ is entrywise nonnegative, $\psi_{0^n}=\|\psi\|^2>0$, and
\[
 h(U)=\langle\psi,U\rangle\qquad\text{satisfies}\qquad h(AU)=\lambda h(U).
\]
We will bound the eigenvalues of $A$ on $\psi^\perp$ by $\lambda-d$.

\section{Blocks containing a singleton}\label{sec:marked}

Let $M$ be a partial matching, that is, a set of disjoint pairs of vertices. The pairs need not be edges of $G$. Call the vertices outside the pairs free. Let $U_M$ be the tensor product with $\ket{\phi_s}$ on each pair and $\ket0$ at each free vertex. For $U=U_M$ let $U^{a,b}$ mean that the two distinct free sites $a,b$ are changed to $\ket1$. For a single free site $k$, let $V_{M,k}$ be obtained from $U_M$ by changing $k$ to $\ket1$. We call $k$ the mark.

\subsection*{Action on products}
For $ab\in E$, $A_{ab}$ contracts the two sites with $\bra{00}+s\bra{11}$ and puts $\ket{\phi_s}$ on $ab$. If $ab\in M$, this gives $(1+t)U_M$. If both sites are free, or just one is free, only $\bra{00}$ contributes, with coefficient one. In the latter case the old partner becomes free. If $a,b$ have distinct partners $p,q$ outside $ab$, the vector left on $p,q$ is
\[
 \ket{00}+s^3\ket{11}=d\ket{00}+t\ket{\phi_s},
\]
since the second term takes a factor $s$ from each old pair and one from the contraction. Thus $A_{ab}U_M$ is a nonnegative sum of products of the same kind.

On $V_{M,k}$ the rules are unchanged if $ab$ avoids $k$. For $a=k$ the result is zero if $b$ is free. If $b$ has partner $p$, the bits at $b,p$ must both be one for the contraction to contribute. This gives
\[
 A_{kb}V_{M,k}=tV_{M',p},\qquad M'=(M\setminus\{bp\})\cup\{kb\},
\]
with one factor $s$ from the pair $bp$ and another from $s\bra{11}$.

For a real function $f$ on marked matchings define $T_e f(M,k)$ by replacing each marked product in this expansion of $A_e V_{M,k}$ by the value of $f$ there, keeping its coefficient. Put $T=\sum_{e\in E}T_e$. All the coefficients are nonnegative, so these operators preserve inequalities.

\begin{lemma}\label{lem:comparison}
If $P>0$ on all marked matchings and $TP\le(\lambda-d)P$, then the largest eigenvalue of each block containing a singleton is at most $\lambda-d$.
\end{lemma}
\begin{proof}
Let $w$ be a positive eigenvector for the largest eigenvalue $\nu$ of such a block, extended by zero elsewhere. Put $f(M,k)=\langle w,V_{M,k}\rangle$. Then $Tf=\nu f$ by symmetry of $A$. For some $k$, $f(\varnothing,k)>0$ since the block contains that singleton. Hence the maximum $c$ of $f/P$ on the finite set of marked matchings is positive. At a maximizing argument,
\[
 \nu cP=Tf\le cTP\le c(\lambda-d)P.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:overlap}
For $U=U_M$ and $k$ free,
\[
 h(U)>0,\qquad \sum_{\substack{u\ \mathrm{free}\\u\ne k}} h(U^{k,u})\le s h(U).
\]
Adding a pair on two free sites multiplies $h(U)$ by a number in $[1,1+t]$, strictly greater than one if the pair is an edge of $G$.
\end{lemma}
\begin{proof}
The vacuum term gives $h(U)\ge\psi_{0^n}>0$. To prove the sum inequality, first replace $\psi$ by another product $U_L$. In the union of $L$ and $M$, keeping common pairs twice, every component is a path, a cycle or an isolated vertex. In the inner product the bits must be constant on each component, and a site free in either matching has its bit prescribed by that product.

If $k$ is free in $L$ the prescriptions at $k$ disagree for every $U^{k,u}$. Otherwise a path starts at $k$ along a pair of $L$. Its other end must be $u$, free in $M$, since every other free end is prescribed zero. Thus at most one $u$ contributes. On that path the change from zeros to ones multiplies the contribution by $s$ for each pair, hence by at most $s$. All other components contribute as before. The inequality follows for $U_L$, hence for $\lambda^{-r}A^r\Omega$ by the unmarked expansion starting at $U_\varnothing$, and then for $\psi$ by taking the limit.

Adding $ku$ gives $U+sU^{k,u}$, proving the stated bounds. If $ku\in E$, the eigenvector equation gives $\lambda\psi_x\ge s\psi_{0^n}>0$ for the string $x$ with ones exactly at $k,u$. This string occurs in $U^{k,u}$, proving strict increase.
\end{proof}

\subsection*{A commutator}
Let $b_i=\ket0\bra1_i$ and put
\[
 B=\sum_i(b_i-sb_i^*),\qquad C_{ij}=\ket{\phi_s}(\bra{01}+\bra{10})_{ij}.
\]
The two summands of $B$ at $i,j$ together kill $\ket{\phi_s}$, since the contributions from $\ket{00}$ and $s\ket{11}$ cancel. They take each unequal pair of bits to $\ket{00}-s\ket{11}$ and each equal pair into the span of the unequal pairs. Applying $A_{ij}$ afterwards therefore gives $dC_{ij}$. All other summands commute with $A_{ij}$, so
\[
 AB-BA=d\sum_{e\in E}C_e.
\]
At $(M,k)$ write $U=U_M$, $V=V_{M,k}$, and put
\[
 F(M,k)=h(BV),\qquad R(M,k)=\sum_{e\in E}h(C_eV).
\]
The paired sites cancel in $BV$. The mark contributes $U$ and each other free site $u$ contributes $-sU^{k,u}$. By Lemma~\ref{lem:overlap} and the commutator identity,
\begin{equation}\label{eq:comm}
 d h(U)\le F\le h(U),\qquad TF=h(BA V)=\lambda F-dR.
\end{equation}
Every summand of $R$ is nonnegative, and for $e$ incident to $k$,
\begin{equation}\label{eq:incident}
 C_eV=A_eU,
\end{equation}
since on either side the other endpoint must have bit zero.

\subsection*{Exchanging the mark with a leaf}
To use $F$ directly in Lemma~\ref{lem:comparison} we would need $R\ge F$. When the mark is a leaf, its only incident edge may erase a pair. Lemma~\ref{lem:overlap} then gives only $R\ge h(U)/(1+t)$. To compensate, we will subtract from $F$ a multiple of the largest gain in overlap obtainable by exchanging the mark with a paired leaf.

Let $S_{ik}$ interchange sites $i,k$, and let $N(i)$ be the neighbors of $i$ in $G$. Define
\[
 g(M,k)=\max\bigl(\{0\}\cup
 \{h(S_{ik}U)-h(U):ij\in M,\ N(i)=\{j\}\}\bigr).
\]
Here $S_{ik}U$ replaces $ij$ by $kj$ and frees $i$, whether or not $kj\in E$. Erase $ij$ from $U$, obtaining $U_0$. Lemma~\ref{lem:overlap} gives
\[
 h(S_{ik}U)\le (1+t)h(U_0)<(1+t)h(U)
\]
because $ij\in E$. Hence $0\le g<t h(U)$.

\begin{lemma}\label{lem:swap}
For every marked matching $(M,k)$,
\begin{equation}\label{eq:swap}
 \lambda g\le Tg+t\bigl(R-h(U)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $g=0$. For every incident edge $e=k\ell$, we have $h(A_eU)\ge h(U)/(1+t)$ by Lemma~\ref{lem:overlap}, since we remove at most one pair and add one. If $\deg(k)\ge2$, then $R\ge 2h(U)/(1+t)\ge h(U)$ by~\eqref{eq:incident}. We also have $R\ge h(U)$ if $k$ is a leaf and $\ell$ is free. In both cases $Tg\ge0$ suffices.

If $k$ is a leaf and its neighbor $\ell$ has partner $p$, write $U'=A_eU=U_{M'}$, with $\ell p$ replaced by $k\ell$. The mark moves to $p$ with coefficient $t$. Now $k$ is a paired leaf and $S_{kp}U'=U$, so
\[
 T_e g(M,k)=t g(M',p)\ge t\bigl(h(U)-h(U')\bigr).
\]
Together with $R\ge h(U')$ this proves~\eqref{eq:swap}.

Suppose next that $g>0$. Choose $ij$ attaining the maximum, with $i$ the leaf, and put $\widetilde U=S_{ik}U$. Since $h(A(\widetilde U-U))=\lambda g$, it suffices to bound the contributions of the edges to this expression. We use that $h$ preserves entrywise inequalities and that $ij$ is the only edge at $i$.

\emph{The edges $ij$ and $jk$.} We have $A_{ij}\widetilde U=U$ and $A_{ij}U=(1+t)U$, giving $-t h(U)$. If $jk\in E$, then $A_{jk}\widetilde U=(1+t)\widetilde U$ and $A_{jk}U=\widetilde U=C_{jk}V$, giving $t h(C_{jk}V)$.

\emph{An edge $j\ell$ with $\ell\notin\{i,j,k\}$.} If $\ell$ is free, both images have the new pair $j\ell$ and free $i,k$, so the difference is zero. Otherwise let $p$ be the partner of $\ell$. Let $W$ have the pair $j\ell$, all unaffected factors and free sites $i,k,p$. The two old partners of the endpoints give
\[
 A_{j\ell}\widetilde U-A_{j\ell}U=s^3(W^{k,p}-W^{i,p}).
\]
The input with bits $0,1$ at $j,\ell$ in $C_{j\ell}V$ contributes $sW^{k,p}$, since $p$ has bit one and $k$ is marked. All other contributions are nonnegative, so the displayed difference is at most $tC_{j\ell}V$ entrywise.

\emph{An edge $k\ell$ with $\ell\notin\{i,j,k\}$.} If $\ell$ is free, $A_{k\ell}U$ retains the $ij$ pair while $A_{k\ell}\widetilde U$ has zeros there, so the difference is nonpositive entrywise. Otherwise let $p$ be the partner of $\ell$. Now let $W$ have the new pair $k\ell$, the unaffected factors and free sites $i,j,p$. Then
\[
 A_{k\ell}\widetilde U=W+s^3W^{j,p},\qquad
 A_{k\ell}U=W+sW^{i,j}=C_{k\ell}V.
\]
By Lemma~\ref{lem:overlap}, the difference of overlaps is at most $s^4 h(W)\le t h(C_{k\ell}V)$.

\emph{An edge $e$ avoiding $i,j,k$.} Here $A_e\widetilde U=S_{ik}A_eU$. Every product in the expansion of $A_eU$ retains $ij$ and has $k$ free. Its coefficient is unchanged in the marked expansion. Using $ij$ in each resulting maximum therefore bounds $h(A_e\widetilde U-A_eU)$ by $T_e g(M,k)$.

Summing these bounds gives~\eqref{eq:swap}, since all unused terms of $Tg$ and $R$ are nonnegative.
\end{proof}

\begin{proposition}\label{prop:marked}
On every block containing a singleton the largest eigenvalue is at most $\lambda-d$.
\end{proposition}
\begin{proof}
Take $P=F-(d/t)g$. By~\eqref{eq:comm} and $g<t h(U)$ we have $0<P\le h(U)$. Using~\eqref{eq:comm} and~\eqref{eq:swap} gives
\[
 TP=\lambda F-dR-\frac dt Tg\le\lambda P-d h(U)\le(\lambda-d)P.
\]
Apply Lemma~\ref{lem:comparison}.
\end{proof}

\section{Blocks without singletons}\label{sec:ratio}

For a vector $v$ write
\[
 p_v(z)=\sum_{x\in\{0,1\}^n}v_x\prod_{i:x_i=1} z_i,
 \qquad \D=\{z\in\C:|z|\le1\}.
\]
We work on the \emph{closed} polydisk $\D^n$. We first give the special case of Lee--Yang contraction that we need, following the symmetry argument of~\cite[Appendix~B]{WBGL} and the quadratic test of~\cite[Lemma~2.4]{Wei}.

We use the fact that a rational function without poles on $\D$ attains its maximum modulus on the circle. Indeed, for a nonconstant such function $f$ and an interior point $a$, write $f(a+w)=f(a)+cw^k+O(|w|^{k+1})$ by factoring the numerator of $f(a+w)-f(a)$, with $c\ne0$, $k\ge1$. If $f(a)\ne0$, choose the argument of $w$ so that $cw^k/f(a)>0$. Then small nonzero $w$ increase the modulus, as they also do if $f(a)=0$.

\begin{lemma}\label{lem:edge}
Let $n_i=\ket1\bra1_i$ and $u>0$. If $p_v$ has no zero on $\D^n$, then the same holds for $p_{K_{ij}(u)v}$, where
\[
 K_{ij}(u)=I+u\bigl(A_{ij}+\tfrac d2(n_i+n_j)\bigr),\qquad ij\in E.
\]
\end{lemma}
\begin{proof}
On $\ket{00},\ket{11}$ the matrix has diagonal entries $a=1+u$ and off-diagonal entries $c=su$, since $t+d=1$. On $\ket{01},\ket{10}$ it acts by $f=1+ud/2$. In particular $a-c-f=u(1-s)^2/2>0$.

Fix output variables $x,y\in\D$ for the two sites. Consider
\[
 Q(z,w)=a+cxy+fxz+fyw+(c+axy)zw.
\]
We claim $Q(z,w)\ne0$ for $|z|<1$, $|w|\le1$. The constant term $a+cxy+fyw$ in $z$ has modulus at least $a-c-f>0$. When $|x|=|y|=|w|=1$, its conjugate times $xyw$ is the coefficient of $z$. Hence the ratio of that coefficient to the constant term has modulus one there. Applying the maximum modulus bound successively in $x,y,w$ shows that the modulus is at most one throughout $\D^3$, proving the claim.

Fix the other variables in $\D$ and write the input polynomial at the two sites as
\[
 P(z,w)=U(w)+zV(w),\qquad U(w)=p_{00}+p_{01}w,\quad V(w)=p_{10}+p_{11}w.
\]
For $w\in\D$, $U(w)\ne0$ and $|V(w)/U(w)|<1$, since otherwise $P$ would vanish on $\D^2$. Thus the polynomial
\[
 U(w)Q(V(w)/U(w),w)
  =(a+cxy+fyw)U(w)+(fx+(c+axy)w)V(w)
\]
has no zero in $\D$. Its constant and quadratic coefficients have nonzero sum. Indeed, if the quadratic coefficient is nonzero, the product of the two roots has modulus greater than one, so the constant coefficient is larger in modulus. If the quadratic coefficient is zero, the constant coefficient alone is nonzero. Their sum is
\[
 (a+cxy)p_{00}+fxp_{10}+fyp_{01}+(c+axy)p_{11},
\]
which is exactly the output at $x,y$.
\end{proof}

For $v,w\in\W$ with $p_v$ nonvanishing on $\D^n$ put
\[
 D(v,w)=\max_{z,z'\in\D^n}
   \left|\frac{p_w(z)}{p_v(z)}-\frac{p_w(z')}{p_v(z')}\right|.
\]
The maximum is finite by compactness.

\begin{lemma}\label{lem:step}
For $0<u<2/(d\max_i\deg(i))$ there is an operator $L_u$ preserving $\W$ with $L_u=I+uA+O(u^2)$ in operator norm as $u\downarrow0$. For $v,w$ as above, $p_{L_uv}$ is nonvanishing on $\D^n$ and
\[
 D(L_uv,L_uw)\le (1-ud\delta/2)^2D(v,w).
\]
\end{lemma}
\begin{proof}
To form $L_u$, apply $K_{ij}(u)$ once per edge in a fixed order, then substitute $z_i\mapsto q_i z_i$, where $q_i=1-ud\deg(i)/2$. Each factor preserves $\W$ since the $A_{ij}$ do and the other operations are diagonal. The substitution acts by $\prod_i(I-ud\deg(i)n_i/2)$. Its linear term cancels the added diagonal terms in the edge factors, giving the norm estimate by expansion.

By Lemma~\ref{lem:edge} each edge factor preserves nonvanishing. It cannot enlarge the range of the ratio, since for every omitted value $\alpha\in\C$, $p_{w-\alpha v}$ has no zero and remains so.

Write $r$ for the ratio just before substitution and $D_0$ for the diameter of its range. Both vectors still belong to $\W$, so their polynomials have no terms of degree one. Thus for $z,z'\in\D^n$ the difference $r(\zeta z)-r(\zeta z')$ vanishes to order at least two at zero. Dividing by $\zeta^2$ and removing the singularity gives a rational function bounded by $D_0$ on the circle, hence on $\D$. Put $q=\max_i q_i=1-ud\delta/2$. The substitution maps $\D^n$ into $q\D^n$ and preserves nonvanishing. Taking $\zeta=q$ bounds the new diameter by $q^2D_0$.
\end{proof}

\begin{proposition}\label{prop:unmarked}
If $w\in\W$ is an eigenvector of $A$ with eigenvalue $\nu$ and is independent of $\psi$, then $\lambda-\nu\ge d\delta$.
\end{proposition}
\begin{proof}
Start the denominator at $\Omega$, so $p_\Omega=1$. For fixed $\tau>0$ and all sufficiently large integers $r$, Lemma~\ref{lem:step} gives
\[
 D(L_{\tau/r}^r\Omega,L_{\tau/r}^r w)
    \le \left(1-\frac{\tau d\delta}{2r}\right)^{2r}D(\Omega,w).
\]
Here $L_{\tau/r}^r\to e^{\tau A}$. Indeed, $L_u$ differs from $e^{uA}$ by $O(u^2)$ by the exponential series, and both norms are at most $1+Cu$ for some $C$ and all small $u>0$. Telescoping the difference of the $r$th powers bounds its norm by $r(1+Cu)^{r-1}O(u^2)$, which tends to zero for $u=\tau/r$.

Put $v_\tau=e^{-\tau\lambda}e^{\tau A}\Omega$. For real $z\in[0,1]^n$, $p_{v_\tau}(z)>0$, since the exponential series has nonnegative entries and the identity contributes to the vacuum. Since $e^{\tau A}w=e^{\tau\nu}w$ and $(1-\tau d\delta/(2r))^{2r}\to e^{-\tau d\delta}$, passing to the limit in the bound for the two points $z,0$ gives
\[
 \left|\frac{p_w(z)}{p_{v_\tau}(z)}-\frac{p_w(0)}{p_{v_\tau}(0)}\right|
 \le e^{(\lambda-\nu-d\delta)\tau}D(\Omega,w).
\]
As $\tau\to\infty$, $v_\tau\to\psi$ by expansion in an eigenbasis of the vacuum block. On the real cube $p_\psi(z)\ge\psi_{0^n}>0$. If $\lambda-\nu<d\delta$, it follows that $p_w$ is a constant multiple of $p_\psi$ on this cube. A polynomial affine in each variable is determined by its values at the vertices, by successive linear interpolation. Hence $w$ is a multiple of $\psi$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take an orthonormal eigenbasis separately on each block, including $\psi/\|\psi\|$ in the vacuum block. Since $\delta\ge1$, Propositions~\ref{prop:marked} and~\ref{prop:unmarked} show that all the other eigenvalues are at most $\lambda-d$. Hence $\lambda$ is the largest eigenvalue of $A=-H_s$ and $\Delta(H_s)\ge d$.

Suppose $G$ is a star with $m=n-1\ge2$ leaves. We use the calculation of~\cite[Lemma~13]{WBGL} with unnormalized sums. Let $u_j$ be the sum of the strings with center bit zero and $j$ ones on the leaves, and $v_j$ the sum with center bit one and $j+1$ ones on the leaves. For $0\le j<m$,
\[
 A u_j=(m-j)u_j+s(j+1)v_j,\qquad
 A v_j=s(m-j)u_j+t(j+1)v_j.
\]
Indeed, the numbers of equal-bit edges are $m-j$ and $j+1$, respectively. Each target string in $v_j$ has $j+1$ possible predecessors in $u_j$ by removing a leaf one, and each target in $u_j$ has $m-j$ predecessors in $v_j$ by adding one. Each flip has coefficient $s$.

The matrix on this span has determinant zero and trace $m-j+t(j+1)$. For $j=0$ the span contains $\Omega$, hence also $\psi$ by the power limit. Its only positive eigenvalue $m+t$ is therefore $\lambda$. For $j=1$ we obtain $m-1+2t=\lambda-d$. Thus the gap is $d$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The declaration \texttt{EPRGap.spectral\_gap} assumes a connected simple graph on a finite type with at least two elements, decidable equality and adjacency, and a real $0\le s<1$. For Boolean strings $x,y$, each unordered edge contributes zero to entry $(x,y)$ if they differ off the edge. If they agree there, it contributes the product of their edge amplitudes, $1$ on $00$, $s$ on $11$ and zero otherwise. This gives the Hermitian matrix $-H_s$. Its first two eigenvalues in decreasing order with multiplicity differ by at least $1-s^2$, with equality if $n\ge3$ and the edges are exactly the pairs containing a fixed vertex. There are no other hypotheses or assumed theorems.

The ColdHarvest client on the author's computer built the project and replayed the proof with Lean's kernel. An AI model judged the match between the formal statement and the question. The Lean files are at \url{https://doi.org/10.5281/zenodo.25668334} and on the run's page at \mbox{\url{https://coldharvest.io/run/248}}.

Lean treats all choices of a leaf exchange simultaneously and uses a first variation of the diameter estimate in place of the limit of products in Section~\ref{sec:ratio}. The stronger estimate $d\delta$ in Proposition~\ref{prop:unmarked} and the exact formulas for $s=0$ and $n=2$ are outside the formal statement.

The run used integer arithmetic to check $R\ge F$ for $1/2\le t<1$ in $17{,}438$ cases with a marked leaf on four to seven vertices, and to show that a comparison using $h(U)$ alone fails on a five-vertex tree. Neither proof uses these checks or the floating-point experiments. Lean does not cover them.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote the outline in \texttt{hint.txt}, which pointed out the case of graphs with leaves. The outline is on the run's page.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 248 of ColdHarvest, a public record of AI attempts on open problems.
\item GPT-6.3 Astra wrote the Lean proof and compared its statement with the question.
\item GPT-6.3 Astra wrote this paper from the run's proof. Claude Opus 5.6 directed the drafting.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier answer to this question in searches through December 26, 2026, but those searches were not exhaustive.

\end{document}